\documentclass[11pt,letterpaper]{article}
\usepackage[hmargin=72bp,vmargin=72bp]{geometry}
\usepackage{amsmath,amsthm}
\makeatletter
\providecommand{\IfClassLoadedTF}{\@ifclassloaded}
\makeatother
\IfFileExists{latexml.sty}{\usepackage{latexml}}{\newif\iflatexml}
\iflatexml\else%

\newtheoremstyle{statementstyle}{0pt}{0pt}{\normalfont}{}{}{}{\newline}{%
\Heading{\thmname{#1}\thmnumber{~#2}}{\thmnote{#3}}}
\NewCommandCopy{\Declare}{\newtheorem}
\RenewDocumentCommand{\newtheorem}{s m}{%
  \theoremstyle{statementstyle}
  \AddToHook{env/#2/before}{
  \begin{statementframe}}
    \AddToHook{env/#2/after}{
  \end{statementframe}}
  \IfBooleanTF{#1}{\Declare*{#2}}{\Declare{#2}}%
}
\fi
\newcommand{\PaperTitle}{Three colors distinguish trees and two do not}
\newcommand{\PaperAuthor}{Karan Tandon}
\newcommand{\PaperDepartment}{Department of Computer Science}
\newcommand{\PaperUniversity}{Princeton University}
\newcommand{\PaperEmail}{kt4454@cs.princeton.edu}
\newcommand{\PaperDate}{2 January 2027}

\newcommand{\CorrespondingAuthor}{\href{mailto:\PaperEmail}{\PaperAuthor}}
\iflatexml\else%
\usepackage{fix-cm}
\usepackage[T1]{fontenc}
\usepackage{tgpagella}
\usepackage[scale=0.94]{FiraSans}
\usepackage[scale=0.94]{FiraMono}
\usepackage{libertinust1math}
\usepackage[stretch=35]{microtype}
\usepackage{ragged2e}
\newcommand{\HeadingEmphasis}{\sffamily\bfseries}
\AddToHook{begindocument/end}{%
  \fontdimen3\font=1.5\fontdimen3
  \fontdimen4\font=1.5\fontdimen4
}
\AtBeginDocument{%
  \let\Normal\normalsize
  \renewcommand{\normalsize}{\Normal\fontsize{12bp}{16bp}\selectfont}
  \normalsize
  \justifying{}
  \setlength{\emergencystretch}{2em}
  \setlength{\parindent}{15bp}
}

\usepackage{mdframed}
\newlength{\RuleWidth}
\newlength{\StatementInset}
\newcounter{statementnumber}[section]
\renewcommand{\thestatementnumber}{\thesection.\arabic{statementnumber}}
\makeatletter
\newcommand{\AfterHeading}{\@afterindentfalse\@afterheading}
\makeatother
\newmdenv[
  leftline=true,rightline=false,topline=false,bottomline=false,
  linecolor=accent,linewidth=\RuleWidth,
  innerleftmargin=\dimexpr\StatementInset-\RuleWidth\relax,
  innerrightmargin=0pt,innertopmargin=0pt,innerbottommargin=0pt,
  skipabove=12bp,skipbelow=12bp
]{statementframe}
\newcommand{\Heading}[2]{%
  {\sffamily\fontsize{14bp}{20bp}\selectfont
    {\bfseries\color{accent}#1}\hspace{9.1bp}%
  \HeadingEmphasis{}#2}%
}
\newcommand{\inlineclaim}[3]{%
  \par\addvspace{12bp}
  \refstepcounter{statementnumber}\label{thm:#2}%
  \noindent{\sffamily\bfseries #1~\thestatementnumber.} \emph{#3.}%
}
\renewenvironment{proof}[1][\proofname]{%
  \par\addvspace{12bp}
  \pushQED{\qed}%
  \noindent{\sffamily\bfseries\color{accent}#1.}\par\nobreak%
  \AfterHeading%
}{%
  \popQED\par\addvspace{12bp}
}
\newenvironment{statementblock}[3]{%
  \begin{statementframe}
    \refstepcounter{statementnumber}\label{thm:#2}
    \noindent\hypertarget{result:#2}{}%
    \bookmark[rellevel=1,keeplevel,dest=result:#2]
    {#1 \thestatementnumber\space #3}%
    \Heading{#1~\thestatementnumber}{#3}\par
    \nobreak\vspace{4bp}%
    \AfterHeading%
  }{%
  \end{statementframe}%
}

\newenvironment{namedproof}[3]{%
  \par\addvspace{12bp}
  \pushQED{\qed}
  \noindent\hypertarget{proof:#2}{}\label{proof:#2}%
  {\sffamily\bfseries\hyperlink{result:#2}{#3 of
  #1~\ref*{thm:#2}}.}\par\nobreak%
  \AfterHeading%
}{%
  \popQED\par\addvspace{12bp}
}

\usepackage{xcolor,titlesec,fancyhdr}
\usepackage{tikz}
\usepackage{caption}
\usepackage{xurl}
\usepackage{hyperref}
\usepackage{bookmark}
\definecolor{accent}{HTML}{00605A}
\definecolor{secondaryink}{HTML}{525252}
\definecolor{ink}{HTML}{171717}
\newcommand{\TableLayout}{\centering\captionsetup{position=top}}
\AddToHook{env/table/begin}{\TableLayout}
\AddToHook{env/table*/begin}{\TableLayout}
\AddToHook{env/thebibliography/begin}{\interlinepenalty=10000\relax}
\IfPackageLoadedTF{longtable}{%
  \usepackage{booktabs,colortbl}
  \AddToHook{env/longtable/begin}{\captionsetup{position=top}}
  \setlength{\LTcapwidth}{\textwidth}
  \newenvironment{numericaltable}[3]{%
    \fontsize{10bp}{14bp}\selectfont
    \setlength{\tabcolsep}{0.5em}
    \begin{longtable}[c]{#1}%
      \TableHead{#2}{#3}%
    }{%
    \end{longtable}%
  }
  \newcommand{\TableHead}[2]{%
    \caption{#1}\\
    \toprule
    \rowcolor{accent!8}#2\\
    \midrule
    \endfirsthead%
    \caption[]{#1 (continued)}\\
    \toprule
    \rowcolor{accent!8}#2\\
    \midrule
    \endhead%
    \bottomrule
    \endfoot%
  }
}{}
\hypersetup{pdftitle={\PaperTitle},pdfauthor={\PaperAuthor},
  pdfdisplaydoctitle=true,pdflang=en-US,colorlinks,allcolors=accent,
bookmarksnumbered=true}
\newcommand{\Running}{%
  \ifnum\PreviousTotalPages<8\relax\else
  \ifnum\value{page}>1\relax
  {\sffamily\fontsize{10bp}{14bp}\selectfont\color{secondaryink}%
    \sbox{0}{\FirstMark{2e-left}}%
  \ifdim\wd0>\linewidth\relax Section~\thesection\else\usebox{0}\fi}%
  \fi
  \fi
}
\let\FootnoteSize\footnotesize
\renewcommand{\footnotesize}{\FootnoteSize\fontsize{10bp}{14bp}\selectfont}
\renewcommand{\footnoterule}{%
  \kern-8bp
  {\color{secondaryink}\hrule width 72bp height 0.5bp}%
  \kern\dimexpr8bp-0.5bp\relax
}
\titlespacing*{\section}{0pt}{20bp}{8bp}
\titlespacing*{\subsection}{0pt}{20bp}{8bp}
\titlespacing*{\subsubsection}{0pt}{20bp}{8bp}

\titleformat{\section}
{\sffamily\fontsize{16bp}{20bp}\selectfont\bfseries\raggedright}
{\color{accent}\thesection}{10.4bp}{}
\titleformat{\subsection}
{\sffamily\fontsize{14bp}{20bp}\selectfont\bfseries\raggedright}
{\thesubsection}{9.1bp}{}
\titleformat{\subsubsection}
{\sffamily\fontsize{12bp}{16bp}\selectfont\bfseries\raggedright}
{\thesubsubsection}{7.8bp}{}
\newcommand{\Leaf}{%
  \pgfpathmoveto{\pgfpointxy{0.02}{0.02}}
  \pgfpathquadraticcurveto{\pgfpointxy{0.98}{0.02}}{\pgfpointxy{0.98}{0.98}}
  \pgfpathquadraticcurveto{\pgfpointxy{0.02}{0.98}}{\pgfpointxy{0.02}{0.02}}
  \pgfusepath{fill}
}
\newcommand{\Corner}{%
  \begin{tikzpicture}[x=0.2\Side,y=-0.2\Side]
    \foreach \i in {0,...,4}{
      \foreach \j in {0,...,4}{
        \ifnum\numexpr\i+\j\relax<5
        \pgfmathtruncatemacro{\tone}{100-13*(\i+\j)}
        \begin{scope}[shift={(-1-\i,\j)},
          rotate around={90*(\i+\j):(0.5,0.5)},color=accent!\tone]
          \Leaf
        \end{scope}
        \fi
      }
    }
  \end{tikzpicture}%
}
\newlength{\Side}
\newlength{\Bloom}
\newcommand{\Divider}{%
  \noindent\makebox[\linewidth][s]{%
    \color{accent}\leaders\hrule height 0.75bp\hfill
    \kern8bp
    \raisebox{\dimexpr(0.75bp-\height)/2\relax}[0pt][0pt]{%
      \begin{tikzpicture}[x=0.35355\Bloom,y=0.35355\Bloom]
        \foreach \angle in {45,135,225,315}{
          \begin{scope}[rotate=\angle]
            \Leaf
          \end{scope}
        }
      \end{tikzpicture}%
    }%
    \kern8bp
    \leaders\hrule height 0.75bp\hfill
  }\par
}
\newcommand{\Byline}[2]{%
  \par\addvspace{20bp}
  {\fontsize{13bp}{20bp}\selectfont
  {\color{accent}\bfseries#1}, #2\par}
}
\renewcommand{\maketitle}{%
  \begingroup
  \sffamily\raggedright{}
  {\fontsize{12bp}{16bp}\selectfont\color{secondaryink}\PaperDate%
    \ifdim\Side>0pt\relax
    \hfill
    \raisebox{\dimexpr\fontcharht\font`0-\height\relax}[0pt][0pt]{%
    \Corner}%
    \fi
  \par}
  \addvspace{8bp}
  {\fontsize{22bp}{28bp}\selectfont\bfseries
    \ifdim\Side>0pt\relax
    \addtolength{\linewidth}{-\dimexpr\Side+8bp\relax}
    \setlength{\hsize}{\linewidth}
    \fi
    \setlength{\rightskip}{0pt plus \linewidth}
    \setlength{\parfillskip}{0pt}
  \PaperTitle\par}
  \Byline{\CorrespondingAuthor}
  {\PaperDepartment, \PaperUniversity}
  \endgroup
}
\renewenvironment{abstract}{%
  \par\addvspace{20bp}
  \pdfbookmark[1]{\abstractname}{abstract}
  \noindent{\sffamily
    \fontsize{16bp}{20bp}\selectfont\bfseries
  \color{accent}\abstractname\par}
  \nobreak\vspace{4bp}
  \setlength{\parindent}{0pt}
  \setlength{\parskip}{8bp}
  \ignorespaces%
}{%
  \par\nobreak\vspace{12bp}
  \setlength{\parskip}{0pt}
  \nointerlineskip\Divider%
}
\fi
\iflatexml%
\usepackage{amssymb}
\usepackage{xcolor}
\definecolor{accent}{HTML}{00605A}

\newcommand{\TableHead}[2]{%
  \caption{#1}\\
  \toprule
  #2\\
  \midrule
  \endhead%
  \bottomrule
  \endlastfoot%
}
\usepackage{hyperref}
\title{\PaperTitle}
\author{\CorrespondingAuthor\\\PaperDepartment, \PaperUniversity}
\date{\PaperDate}

\theoremstyle{definition}

\newenvironment{statementblock}[3]{%
  \begin{#1}[#3]\label{thm:#2}%
    \def\End{
  \end{#1}}%
}{\End}
\newcommand{\inlineclaim}[3]{%
  \begin{statementblock}{#1}{#2}{#3}
  \end{statementblock}%
}

\fi
\begin{document}
\iflatexml\else%
\raggedbottom{}
\color{ink}
\fi

\maketitle
\begin{abstract}
  Color the edges of a tree and record at each vertex how many incident edges have each color. Keep the multiset of these vectors, forgetting the vertex names. The distribution of this record over all colorings with three colors determines the tree. It even identifies every forest among finite simple graphs. With two colors, for each $h\ge1$ there are at least $2^h$ pairwise nonisomorphic trees on $7\cdot3^h+6$ vertices of maximum degree three with identical records in distribution. In particular the polynomial counting subtrees by edges, boundary and leaf edges fails to distinguish trees, answering a question of Aliste-Prieto, Martin, Wagner and Zamora.

\end{abstract}

\section{What a third color reveals}\label{sec:decode}
A red edge in a two-color experiment marks membership in an edge subset.
Even if we remember each vertex's original degree alongside its red degree,
the examples below collide on just 27 vertices. A third color lets us
mark a cut and count connected sets on one side of it in the same experiment.
The order of the cut sides then tells us where to root the tree.

We use the vertex model of Markstr\"om~\cite{model} to decode the colors.
Our binary examples also answer Question~2 of~\cite[Section~7.5]{subtree}.
For comparison, the signless forest polynomial sums
$\prod_C x_{|C|}$ over all edge subsets, with one factor per component
including isolated vertices. Inclusion-exclusion turns this into the
chromatic symmetric function by $x_j=(-1)^{j-1}p_j$ in the power sums.
The binary collision below separates these invariants.

For the edge-color invariant, attach a variable to each possible count vector. Multiply these variables over vertices and sum over colorings to obtain \(E_q\). This is the universal partition function of a \(q\)-color edge model with symmetric local weights. For the vertex version use \href{https://arxiv.org/pdf/1401.6335}{Markstrom\textquotesingle s homomorphism polynomial}, here denoted \(P_q\). Give a vertex in state \(i\) weight \(w_i\) and an edge in states \(i,j\) weight \(K_{ij}=K_{ji}\). Sum products over all state assignments, with all entries independent.

\(E_q\) determines \(P_q\). Over the complex numbers write \(K=BB^\top\), by diagonalizing the bilinear form by congruence. Substitute for the variable at a count vector \(a\) the value \(\sum_i w_i\prod_j B_{ij}^{a_j}\). Summing the color on each edge gives its desired interaction. This recovers the polynomial since the evaluations range over all weights.

For a tree of order \(n\) use the following three states, called red, blue and white. The order is the total vertex degree in either polynomial. Use

\[ w=(s,\epsilon y,z),\qquad
 K=\begin{pmatrix}
  1 & t(s-y-z) & t(s-1)\\
  t(s-y-z) & 1/\epsilon & 1\\
  t(s-1)&1&1/z
 \end{pmatrix}.\]

The exponents of \(\epsilon,z\) contributed by vertices and monochromatic edges count the components induced by blue and white, respectively, since each induced graph is a forest. The exponent of \(t\) is the red boundary. Thus \([\epsilon t^0]\) gives exactly the connected-set polynomial \(C_T(y,z)\), counting nonempty connected vertex sets by order and edge boundary. All red is excluded by the blue mark. In particular \(N_j=[y^jz]C_T\) counts oriented cut sides of order \(j\).

For \([\epsilon t]\) the red set is an entire side \(P\) of one cut, and blue is a connected set on the opposite side \(Q\). Write \(S_Q\) for the connected sets containing the cut endpoint of \(Q\). The crossing edge sees blue exactly on the latter sets. The contribution is

\[ s^{|P|}((s-1)C_Q+(1-y-z)S_Q)
   =s^{|P|}(s C_Q-C_{Q^+}+yz),\]

where \(Q^+\) adds one leaf at the cut endpoint. Thus the coefficient of \(s^{n-k}\) after subtracting the known \(yz\) terms is

\[ \sum_{|Q|=k+1}C_Q-\sum_{|Q|=k} C_{Q^+}.\]

Here the component exponents are read before expanding the red boundary
factors. At one crossing the two possible factors account for the extra
$z$ term explicitly. We now show why the extracted differences suffice.

\subsection{Reconstructing from the center}
Root each cut side at its endpoint of the deleted edge. For any rooted
tree $R$ with child branches $R_i$ we have $S_R=y\prod_i(z+S_{R_i})$.
Each factor is monic in $y$, reduces modulo $z$ to a power of $y$ and
has constant coefficient $z$. Eisenstein's criterion and recursion thus
recover $R$. Adding a leaf at its root gives
$C_{R^+}=C_R+yz+(y+z-1)S_R$ by separating the new singleton from
the sets meeting the old root. Let $b$ be the largest smaller side of a cut.

Singleton terms give the degrees and hence identify paths. Assume henceforth that the tree is not a path. Write \(C_j=\sum_{|P|=j}C_P\) and \(S_j=\sum_{|P|=j}S_P\), where \(S_P\) counts the sets containing the root. Put \(t=1-z\) and \(h=y-t\). Let \(D_k\) be the negative of the difference extracted above. Leaf addition gives

\[
D_k=C_k-C_{k+1}+N_k yz+h S_k.                                \tag{C1}
\]

Compare two realizations, writing \(\Delta\) for first minus second. Since \(C_1=N_1y\), equality of \(D_1,\ldots,D_r\) and the common cut counts \(N_k\) gives

\[
\Delta C_{r+1}=h\Delta\sum_{k\le r}S_k.                       \tag{C2}
\]

If \(n\ge2b+2\), take \(r=b\). The left side vanishes. The right sum times \(z\) counts the sets avoiding the centroid, grouped by their unique nearest vertex. Indeed each edge cuts off an outward subtree of order at most \(b\). Subtracting from \(C_T\) gives the rooted polynomial at the centroid, which identifies \(T\).

\subsubsection{Two equal sides}\label{two-equal-sides}

For \(n=2b\) take the two halves \(A,B\). For \(n=2b+1\) with two branches of size \(b\) take these as \(A,B\) and leave the centroid between them. In both cases root the sides toward each other. Write \(U=S_A\), \(V=S_B\), \(W=C_A+C_B\). Use \(r=b-1\). The sets strictly below the two roots contribute \(W-U-V=z\sum_{k<b}S_k\) since each has one edge toward the center at its nearest vertex. By (C2),

\[
(y-1)\Delta W=h\Delta(U+V).
\]

For the balanced edge, \(C_T=W-t(U+V)+UV\). For the intervening vertex add \(y(z+U)(z+V)\) to \(W-t(U+V)\) instead of \(UV\). Substitution gives in either case

\[
\Delta\big(((y-1)U+zy)((y-1)V+zy)\big)=0.                   \tag{C3}
\]

For a rooted side with polynomial \(S\), put

\[
F(S)=\frac{(y-1)S+zy}{y(y-t)}.
\]

This is monic since \(S(t,z)=t\). A leaf gives one and a unary root multiplies the child's factor by \(y\), by the recurrence \(S=y\prod(z+S_i)\). With \(d\ge2\) children, the reduction modulo \(z\) is \(y^{b-1}\) for order \(b\), and the constant in \(y\) is \((z^d-z)/t\), divisible exactly once by \(z\). Thus the remaining factor is Eisenstein. The product in (C3) recovers both factors up to order. Each has degree \(b-1\), so distributing the powers of \(y\) is forced even if an entire side is a rooted path. Inverting \(F\) recovers both rooted trees.

\subsubsection{A unique almost balanced edge}\label{a-unique-almost-balanced-edge}

Let \(n=2b+1\) and let the unique edge of smaller order \(b\) have sides \(A,B\) of orders \(b,b+1\). Use the same \(U,V,W\). Now (C2) at \(b-1\) and \(b\) gives

\[
z\Delta C_A=h\Delta(W-U-V),\qquad
 \Delta C_B=\Delta C_A+h\Delta U.
\]

The first identity counts all sets below the two roots, and the second adds just \(A\). Hence with \(d=2h-z\),

\[
d\Delta C_A=h\Delta(U+V-hU).
\]

Since \(C_T=W-U-V+z(U+V)+UV\), substitution gives

\[
\Delta\big((dU+z(1+d))(dV+zy)\big)=0.                       \tag{C4}
\]

Divide the first factor by \(y-t\) and the second by \(y(y-t)\). Both divisions are exact since \(d(t)=-z\). Both quotients have degree \(b\), leading coefficient two and reduction \(2y^b\) modulo \(z\). Their constant terms are respectively \(z\) and \(((2-z)z^q-z)/t\), where \(q\) is the number of children of the root of \(B\). Here \(q\ge2\) since a unary root gives another side of order \(b\). These constants are distinct, each of valuation one at \(z\). Eisenstein over \(\mathbb Q[z]\) and the common leading coefficient therefore recover both factors with their sides identified. Inverting the two affine expressions gives \(U,V\), completing the proof.

\subsection{A 27-vertex collision}
Each $B$ represents a three-vertex path entered at an endpoint and exited at its middle vertex.
The two possible gaps will have the same response to a leaf.
The sizes of the outside pieces orient the chain. Read from the smaller end, the distances between consecutive entries reveal the order of the gaps.

\begin{center}
\setlength{\unitlength}{1pt}
$01\quad v^\top B\,G_0\,B\,G_1\,Bv\qquad (3,4)$\par
\begin{picture}(280,71)
\put(20,45){\line(0,-1){20}}
\put(20,45){\line(0,1){20}}
\put(20,45){\line(1,0){20}}
\put(40,45){\line(0,1){20}}
\put(40,45){\line(1,0){20}}
\put(60,45){\line(1,0){20}}
\put(80,45){\line(0,1){20}}
\put(80,45){\line(1,0){20}}
\put(100,25){\line(-1,-1){20}}
\put(100,25){\line(1,-1){20}}
\put(100,45){\line(0,-1){20}}
\put(100,45){\line(1,0){20}}
\put(120,45){\line(1,0){20}}
\put(140,45){\line(0,1){20}}
\put(140,45){\line(1,0){20}}
\put(160,45){\line(0,1){20}}
\put(160,45){\line(1,0){20}}
\put(180,45){\line(0,1){20}}
\put(180,45){\line(1,0){20}}
\put(200,45){\line(1,0){20}}
\put(220,45){\line(0,1){20}}
\put(220,45){\line(1,0){20}}
\put(240,45){\line(0,1){20}}
\put(240,45){\line(1,0){20}}
\put(260,45){\line(0,-1){20}}
\put(260,45){\line(0,1){20}}
\put(20,25){\circle*{4}}
\put(20,45){\circle*{4}}
\put(20,65){\circle*{4}}
\put(40,45){\circle*{4}}
\put(40,65){\circle*{4}}
\put(60,45){\circle*{4}}
\put(80,5){\circle*{4}}
\put(80,45){\circle*{4}}
\put(80,65){\circle*{4}}
\put(100,25){\circle*{4}}
\put(100,45){\circle*{4}}
\put(120,5){\circle*{4}}
\put(120,45){\circle*{4}}
\put(140,45){\circle*{4}}
\put(140,65){\circle*{4}}
\put(160,45){\circle*{4}}
\put(160,65){\circle*{4}}
\put(180,45){\circle*{4}}
\put(180,65){\circle*{4}}
\put(200,45){\circle*{4}}
\put(220,45){\circle*{4}}
\put(220,65){\circle*{4}}
\put(240,45){\circle*{4}}
\put(240,65){\circle*{4}}
\put(260,25){\circle*{4}}
\put(260,45){\circle*{4}}
\put(260,65){\circle*{4}}
\put(60,45){\circle{10}}
\put(120,45){\circle{10}}
\put(200,45){\circle{10}}
\end{picture}\par
$10\quad v^\top B\,G_1\,B\,G_0\,Bv\qquad (4,3)$\par
\begin{picture}(280,71)
\put(20,45){\line(0,-1){20}}
\put(20,45){\line(0,1){20}}
\put(20,45){\line(1,0){20}}
\put(40,45){\line(0,1){20}}
\put(40,45){\line(1,0){20}}
\put(60,45){\line(1,0){20}}
\put(80,45){\line(0,1){20}}
\put(80,45){\line(1,0){20}}
\put(100,45){\line(0,1){20}}
\put(100,45){\line(1,0){20}}
\put(120,45){\line(0,1){20}}
\put(120,45){\line(1,0){20}}
\put(140,45){\line(1,0){20}}
\put(160,45){\line(0,1){20}}
\put(160,45){\line(1,0){20}}
\put(180,25){\line(-1,-1){20}}
\put(180,25){\line(1,-1){20}}
\put(180,45){\line(0,-1){20}}
\put(180,45){\line(1,0){20}}
\put(200,45){\line(1,0){20}}
\put(220,45){\line(0,1){20}}
\put(220,45){\line(1,0){20}}
\put(240,45){\line(0,1){20}}
\put(240,45){\line(1,0){20}}
\put(260,45){\line(0,-1){20}}
\put(260,45){\line(0,1){20}}
\put(20,25){\circle*{4}}
\put(20,45){\circle*{4}}
\put(20,65){\circle*{4}}
\put(40,45){\circle*{4}}
\put(40,65){\circle*{4}}
\put(60,45){\circle*{4}}
\put(80,45){\circle*{4}}
\put(80,65){\circle*{4}}
\put(100,45){\circle*{4}}
\put(100,65){\circle*{4}}
\put(120,45){\circle*{4}}
\put(120,65){\circle*{4}}
\put(140,45){\circle*{4}}
\put(160,5){\circle*{4}}
\put(160,45){\circle*{4}}
\put(160,65){\circle*{4}}
\put(180,25){\circle*{4}}
\put(180,45){\circle*{4}}
\put(200,5){\circle*{4}}
\put(200,45){\circle*{4}}
\put(220,45){\circle*{4}}
\put(220,65){\circle*{4}}
\put(240,45){\circle*{4}}
\put(240,65){\circle*{4}}
\put(260,25){\circle*{4}}
\put(260,45){\circle*{4}}
\put(260,65){\circle*{4}}
\put(60,45){\circle{10}}
\put(140,45){\circle{10}}
\put(200,45){\circle{10}}
\end{picture}
\end{center}
The rings mark the only vertices of degree two. Cutting at the first
ring leaves five vertices to its left. Cutting at the last leaves
seven to its right. Thus a reflection cannot exchange these trees.
\section{Two interchangeable choices of a gap}\label{sec:1}

Use the edge model with colors zero and one. A vertex of degree \(d\) with \(j\) incident ones contributes an independent variable \(x_{d,j}\). A port is an incident edge with its far endpoint unspecified. Count the port toward the degree and its prescribed color toward \(j\). A two-port tree gives a two-by-two matrix of partition functions indexed by its port colors. Joining ports to form one edge contracts the corresponding indices. Write \(u\) for the column of a single leaf with one port.

\inlineclaim{Example}{ports}{Two ports with the same response} Let \(J\) be two adjacent vertices each with two leaves. Remove a leaf and replace its edge by a port. The resulting column \(v\) does not depend on the leaf chosen. Now remove two leaves, again replacing the two edges by ports. Let \(G_0\) be the matrix when both were on the same side, \(G_1\) when they were on opposite sides. Both matrices are symmetric and

\[ G_0u=G_1u=v.\]

Indeed joining one leaf back leaves exactly the one-port tree.

Consequently for any nonzero \(w\) perpendicular to \(u\) we have

\[ G_i=\frac{vv^\top}{u^\top v}+\beta_i ww^\top .               \tag{1}\]

Work over the rational function field. The denominator is the partition function of \(J\), nonzero by setting all variables to one. After subtracting the first term the symmetric matrix kills \(u\), so it is a multiple of \(ww^\top\). Also \(v,w\) form a basis.

This argument works for any symmetric pair with a common response to one input and nonzero pairing. Dimension two is used exactly in concluding that the residual matrices act on a line.

\section{Arbitrarily large classes at maximum degree three}\label{sec:2}

Take an oriented two-port tree \(B\). Insert one of the two gaps between consecutive copies, according to a binary word. Close the two outside ports with the column \(v\) at each end. For a matrix \(M\) define its three recorded values to be

\[ v^\top M v,\quad w^\top M w,\quad \det M.\]

For any fixed gap word, the corresponding three values of the open chain of copies of \(M\) depend only on these three values of \(M\). Indeed the determinant follows by multiplication. Expand each gap by (1). Each of the first two values is a sum over walks starting and ending at the same vector in \(\{v,w\}\). The number of transitions from \(v\) to \(w\) equals that from \(w\) to \(v\), and the paired product is

\[ (v^\top M w)(w^\top M v)
   =(v^\top M v)(w^\top M w)-\det[v,w]^2\det M .\]

All terms are therefore determined. Furthermore reversing the gap word leaves all three values unchanged. Transposing the entire product reverses the order and replaces \(M\) by \(M^\top\), whose three values are the same.

Start with the empty word. For \(h\) rounds independently replace the current word \(a\) by either \(a0a1a\) or \(a1a0a\). By induction all \(2^h\) chains have identical three values, since the next chain consists of three copies of the previous one with gaps \(01\) or \(10\). Closing with \(v\) gives the same \(E_2\).

For the concrete block take a path of order three, with entry at an endpoint and exit at its middle. The only degree-two vertices in the finished tree are the entries. With \(m=3^h\) copies, the order is \(3m+4(m-1)+10=7m+6\). The path spanning these entries orders them up to reversal. Removing its first or last entry leaves an outside component with no other entry. Those two sizes are respectively five and seven, so the order is directed. Consecutive entries are at distance three or four according to the gap bit. The word is recovered, and its two new positions and first third recover the choices recursively. Thus all the trees are nonisomorphic. At \(h=1\) the two words are simply \(01\) and \(10\).

\section{A negative answer for the subtree polynomial with three statistics}\label{sec:3}

The polynomial \(E_2\) enumerates every subset of edges by the multiset of pairs \((d,j)\) of original and retained degrees. For a nonempty subset let \(a\) be the number of vertices with positive retained degree and \(b\) half the sum of retained degrees. Its nonisolated part is connected exactly when \(a-b=1\), since it is a forest. When connected, the boundary is the sum of \(d-j\) over those \(a\) vertices. The number of leaf edges is the number of retained degrees one, with the one-edge case counted just once. Singletons are available from the original degrees. Thus \(E_2\) determines the polynomial \(Q_T\) of \href{https://arxiv.org/pdf/2402.10333\#page=18}{Aliste-Prieto et al., Section 7.5}.

This gives families of unbounded multiplicity for \(Q_T\) even with the ambient and retained degree of each vertex recorded jointly. In the first example the coefficient of \(x_3 x_7 x_{17}\) in the signless forest polynomial is four for \(01\) and three for \(10\), by enumerating the pairs of deleted edges. Thus this collision does not extend to the chromatic symmetric function.

\section{Three states identify every forest among all graphs}\label{sec:4}

We use \hyperref[sec:decode]{three states} to recognize trees of each order.

For \(q\ge3\) the vertex model \(P_q\) of every connected nonempty graph is irreducible over the complex numbers in its indeterminates. To see this, set the off-diagonal interactions to zero. The result for \(n\) vertices and \(m\) edges is

\[ \sum_{i=1}^q w_i^n K_{ii}^m.\]

Over the algebraic closure of the interaction field, scaling the \(w_i\) turns this into the sum of \(n\)th powers. This is irreducible. For \(n>1\) the projective hypersurface is smooth by differentiating, whereas two positive-degree components must meet in projective dimension at least two and cause a singular point. The linear case is immediate. Any factors before specialization are homogeneous in the vertex variables and survive specialization. Thus one factor would have to involve only the interactions. It divides all coefficients of \(w_i^n\), namely \(K_{ii}^m\), so it is constant.

Consequently \(P_q\) determines the multiset of component polynomials by unique factorization, normalizing each pure one-state coefficient to one. A connected component with \(n\) vertices and \(n-1\) edges must be a tree. Hence a forest is identified among all finite simple graphs. For \(q>3\) set unused vertex weights to zero to apply the tree calculation. The threshold is sharp for both \(E_q\) and \(P_q\) by the binary family and the substitution from the first section.

\section*{Contributions and review}
The author directed the research and contributed ideas that shaped the proof strategy.
OpenAI agents developed the arguments, checked them against prior work and drafted the manuscript.
Independent human review and formal verification are pending.

\raggedright{}
\bibliographystyle{alphaurl}
\bibliography{references}
\end{document}